\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage{microtype,xcolor}
\usepackage[unicode,colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}
\hypersetup{pdftitle={Sign changes of Kloosterman sums on moduli with at most three prime factors},pdfauthor={Yilin Liu}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Kl}{\operatorname{Kl}}
\newcommand{\E}{\mathbb E}
\newcommand{\dd}{\,\mathrm d}
\allowdisplaybreaks[1]
\title{Sign changes of Kloosterman sums on moduli\\ with at most three prime factors}
\author{Yilin Liu}
\date{23 November 2026}

\begin{document}
\makeatletter
\begin{center}
{\LARGE\bfseries\parbox{.99\linewidth}{\centering\@title}\par}
\vspace{.8em}
{\large\@author\par}
\vspace{.4em}
{\small\@date\par}
\end{center}
\makeatother

\begin{abstract}
For each sign, we prove that \(\gg X/\log X\) squarefree moduli in \((X,2X]\) with at most three prime factors have a normalized Kloosterman sum of that sign with magnitude bounded below by a positive constant. The bound extends to short arithmetic progressions, uniformly for nonzero coefficients in a small power range. The proof combines Sato--Tate marginals for complementary blocks of prime factors with a centered linear divisor weight.
\end{abstract}

\section{Introduction}

Write \(e(t)=e^{2\pi i t}\). For integers \(A,B\) and a positive modulus \(n\), set
\[
 S(A,B;n)=\sum_{x\bmod n}^{*} e\big((Ax+B\bar x)/n\big),
 \qquad K_{A,B}(n)=\frac{S(A,B;n)}{\sqrt n}.
\]
The sum is over units, and \(\bar x\) is the inverse of \(x\bmod n\). The substitution \(x\mapsto-x\) shows that \(S(A,B;n)\) is real. For \(n>1\), let \(P^-(n)\) be its least prime factor and let \(\omega(n)\) count its distinct prime factors.

\begin{theorem}\label{thm:main}
There are positive constants \(c,\kappa,\epsilon,\sigma,\delta,\alpha\) such that for every sufficiently large \(X\), every \(X^{1-\sigma}\le Y\le X\), every positive integer \(m\le X^\delta\), every reduced class \(a\bmod m\), every pair of nonzero integers \(A,B\) with \(|AB|\le X^\alpha\), and each sign \(s\in\{-1,1\}\), at least \(cY/(\varphi(m)\log X)\) integers \(n\) satisfy
\[
 \begin{gathered}
 X<n\le X+Y,\qquad n\equiv a\pmod m,\qquad \mu^2(n)=1,\\
 \omega(n)\le3,\qquad P^-(n)>X^\epsilon,\qquad sK_{A,B}(n)>\kappa .
 \end{gathered}
\]
\end{theorem}

Fouvry and Michel~\cite{FM} initiated the study of these signs on almost primes. Matom\"aki~\cite{Matomaki} and Xi~\cite{Xi15} developed lower bounds for absolute moments from Sato--Tate marginals. Xiao and Li~\cite[Theorem~1.1]{XL} give \(\gg X/\log X\) moduli of each sign with at most four prime factors in \((X,2X]\). For two prime factors, Drappeau and Maynard~\cite[Corollary~1.3]{DM} obtain sign changes given sufficiently close exceptional zeros.

We partition the prime factors to minimize the difference between the two sums of logarithms. A periodic-coefficient estimate and the multiplicative large sieve give second moments for the two parts. A linear divisor weight then separates the contributions from at most three factors, with its quadratic and cubic terms accounting for the two parity biases of an exceptional character.

\section{Moments on prime boxes}\label{sec:boxes}

For a nonzero integer \(C\) write \(K_C(n)=K_{1,C}(n)\) and \(\Kl(t;p)=K_{1,t}(p)\). The Weil bound gives \(|K_C(n)|\le\tau(n)\). For squarefree \(n=p_1\cdots p_r\), the Chinese remainder theorem gives
\begin{equation}\label{eq:crt}
 K_C(n)=\prod_{i=1}^r Z_i,\qquad
 Z_i=\Kl\big(C\overline{n/p_i}^{\,2};p_i\big).
\end{equation}
The Sato--Tate law \(\nu\) on \([-2,2]\) has density \((2\pi)^{-1}\sqrt{4-z^2}\). Its second moment is \(1\), and its first absolute moment is \(\rho=8/(3\pi)\).

Consider disjoint prime intervals \(I_i\subset[P_i,2P_i]\) in decreasing order, with a prescribed unit class modulo \(m\) in each. Put \(X_0=\prod_i P_i\asymp X\), \(b_i=\log P_i/\log X_0\), and \(b(I)=\sum_{i\in I}b_i\). We take \(r\) fixed and \(\mathbf b\) in compact subsets of \(b_1>\cdots>b_r>0\), away from the equality cases below. In each such subset the nonconstant Chebyshev tests below have sums \(O(X^{1-\eta})\) for some \(\eta>0\), uniformly in the residue restrictions and \(C\) with \(p_i\nmid C\). Thus the limiting assertions hold on boxes containing \(\gg X^{1-\eta/2}\) tuples. Expectations are uniform averages over one box.

\begin{lemma}\label{lem:blocks}
The coordinates \((Z_i)_{i\in I}\) have limiting law \(\nu^{\otimes |I|}\) if
\begin{equation}\label{eq:blocks}
 b(I)<\tfrac12
 \quad\text{or}\quad
 \tfrac12 b_j<b(I)-b_j<\tfrac12(1-b_j)
 \quad\text{for some }j\in I .
\end{equation}
\end{lemma}

\begin{proof}
By polynomial approximation it suffices to test products of \(U_k(Z_i/2)\), where \(U_k\) is the Chebyshev polynomial of the second kind and \(\int U_k(z/2)\dd\nu(z)=0\) for \(k\ge1\). Over \(\mathbb F_p^\times\), the function \(U_k(\Kl(C/u^2;p)/2)\) is the trace of the \(k\)-th symmetric power of the inverse-square pullback of Katz's Kloosterman sheaf, up to a constant sign. Pullback by the finite étale map \(u\mapsto C/u^2\) preserves the connected geometric monodromy \(\mathrm{SL}_2\) for \(p>2\). For \(k\ge1\) the symmetric power is geometrically irreducible of rank \(k+1\) and bounded conductor. Its complete sums against every multiplicative character are \(O_k(\sqrt p)\), uniformly for \(C\not\equiv0\bmod p\), by the trace formula and Deligne's bound~\cite[Lemma~3.2, (3.3)]{Xi20}.

For the first inequality in \eqref{eq:blocks}, put the degree-zero coordinates in the complement and write \(q=\prod_{i\in I}p_i\asymp Q\), \(u=n/q\asymp M\) for the resulting blocks. Chinese remaindering gives multiplicative Fourier coefficients \(O(q^{-1/2})\) for the test as a function of \(u\bmod q\). The principal coefficient gives a saving of order \(Q^{-1/2}\). A character of conductor \(\ell\mid q\) agrees with its inducing primitive character on the support of \(u\), since the prime intervals are disjoint. In a range \(\ell\asymp D\) there are \(O(Q/D)\) possible \(q\) for each conductor. The coefficient is \(O(D^{-1/2})\). With \(\gamma_u\) the indicator of the product of the complementary primes, Cauchy--Schwarz and the multiplicative large sieve~\cite[Theorem~25.15]{Kouk} give the bound
\[
 \frac{Q}{D^{3/2}}\sum_{\ell\asymp D}\ \sum_{\chi\bmod\ell}^{\rm prim}
          \left|\sum_u\gamma_u\chi(u)\right|
 \ll \frac{Q}{\sqrt D}(M+D^2)^{1/2}\|\gamma\|_2
 \ll QM\sqrt{D^{-1}+D/M}.
\]
Here \(\|\gamma\|_2\ll\sqrt M\) by unique factorization in disjoint intervals. Each nonprincipal conductor contains a prime from the box, and \(Q/M\) is smaller than a fixed negative power of \(X\) by \eqref{eq:blocks}. The \(O(\log X)\) conductor ranges therefore give a power saving.

For the second inequality in \eqref{eq:blocks}, a test of degree zero at \(j\) reduces to the first case. Otherwise fix \(p=p_j\) and put \(v=\prod_{i\in I\setminus\{j\}}p_i\asymp N\), \(u=\prod_{i\notin I}p_i\asymp M\), including all degree-zero coordinates in these products. Each of the other tests in \(I\) is periodic in \(u\) modulo its own prime divisor of \(v\). The estimate of Fouvry and Michel~\cite[Proposition~7.2]{FM} for a bounded coefficient periodic in \(u\bmod v\), with the remaining test at \(p\), gives
\[
 \ll MN\left(p^{-1/8}+p^{1/8}N^{-1/4}+\sqrt{N/M}\right).
\]
Both \(p^{1/2}<N\) and \(N<M\) hold with power margins.

For general \(C\), the four off-diagonal pullbacks in \cite[\S7.2]{FM} have arguments
\[
 C[d u_i(u_i-z)]^{-2},\qquad C[dz(u_i-z)]^{-2}\qquad(i=1,2),
\]
where \(p\nmid du_1u_2(u_1-u_2)\). Over the algebraic closure, \(d\) is replaced by \(d/\sqrt C\), so the loci of nontrivial projective wild inertia are still \(\{u_1\},\{0,u_1\},\{u_2\},\{0,u_2\}\). The separable pullbacks retain geometric monodromy \(\mathrm{SL}_2\). The distinct loci rule out rank-one twist identifications, so the same Goursat--Kolchin--Ribet argument gives product monodromy. The tensor of the four nontrivial symmetric powers has no invariant and bounded conductor, giving the complete bound \(O_k(\sqrt p)\). The Weil bound handles the diagonal, and summation over \(p_j\) gives the saving.
\end{proof}

Suppose \(b_1<1/2\). Let \(I\) be the heavier part of a partition minimizing \(|2b(I)-1|\), and write \(t=b(I)>1/2\). Moving any \(j\in I\) to the complement shows \(b_j\ge2t-1\), with equality excluded by the compact cuts. Since \(|I|\ge2\), the smallest \(b_j\) in \(I\) also satisfies \(t-b_j\ge b_j\). Thus \(I\) satisfies the second criterion of \eqref{eq:blocks}, and its complement satisfies the first. Cauchy--Schwarz, using the two product marginals, bounds the mean of \(|K_C|\) by \(1+o(1)\). For \(b_1>1/2\), apply Weil at \(p_1\) and use the product marginal on its complement. In all,
\begin{equation}\label{eq:upper}
 \E |K_C|\le
 \begin{cases}
  1+o(1),& b_1<1/2,\\
  2\rho^{r-1}+o(1),& b_1>1/2
 \end{cases}
 \qquad(r\ge2).
\end{equation}

For two and three prime factors use the regions
\[
 \mathcal D_2=\{b_2>3b_1/4\},\qquad
 \mathcal D_3=\{b_2>b_1/2\},\qquad
 \mathcal S=\{b_3>b_1/2\}\subset\mathcal D_3.
\]
On \(\mathcal D_2\), Lemma~\ref{lem:blocks} gives the law of \(Z_2\). To test \(Z_1\), fix \(p_1=p\) and sum over \(p_2\). Expanding a residue-class indicator modulo \(m\) gives additive phases with total coefficient norm one. For each phase write \(e(vp_2/m)=e(kp_2/p)e(\theta p_2)\) with \(|\theta|\le1/(2p)\). The first twist preserves the bounded conductor and geometric irreducibility of rank \(k'+1\ge2\) for a test of degree \(k'\). At endpoints \(y\asymp P_2\), the prime trace estimate~\cite[Theorem~1.5, (1.3)]{FKM} is \(O_{k',\gamma}(y(1+p/y)^{1/12}p^{-\gamma/2})\) for \(\gamma<1/24\). It saves a power for \(P_2>p^{3/4}\) with a power margin. Differencing the endpoints and applying partial summation to \(e(\theta p_2)\) costs \(O(1+P_2/p)\).

On \(\mathcal D_3\), the pair \(\{2,3\}\) satisfies \eqref{eq:blocks} with \(j=3\), since \(b_3/2<b_2<b_1\). For \(Z_1\), fix \(p_1\) and use the bilinear trace estimate~\cite[Theorem~1.17, (1.6)]{FKM} over \(p_2,p_3\). The term \(p_1^{1/4}P_2^{-1/2}(\log p_1)^{1/2}\) saves a power because \(b_2>b_1/2\). The other terms, \(p_1^{-1/4}\) and \(P_3^{-1/2}\), do so as well. This gives the law of \(Z_1\) and the product law for \(Z_2,Z_3\) as separate marginals.

Matom\"aki's rearrangement bound~\cite[Lemma~2.3]{Matomaki} lower-bounds the mean of a product of two nonnegative variables by the integral of their oppositely ordered quantiles. Xi's numerical lower bounds for the cosine normalization~\cite[\S4.2]{Xi15}, multiplied by \(4\) and \(8\), give
\begin{equation}\label{eq:lower}
 \E |K_C|\ge c_2-o(1)\quad\text{on }\mathcal D_2,\qquad
 \E |K_C|\ge c_3-o(1)\quad\text{on }\mathcal D_3,\qquad
 (c_2,c_3)=(0.44416,0.28448).
\end{equation}
On \(\mathcal S\), also \(\{1,3\}\) satisfies \eqref{eq:blocks} with \(j=1\) because \(b_1/2<b_3<b_2\). In a joint weak limit, each of \(Z_1,Z_2\) consequently has law \(\nu\) conditional on \(Z_3\). Applying the two-variable rearrangement bound to their conditional coupling and integrating against \(|Z_3|\) gives \(\E|K_C|\ge c_2\rho-o(1)\) there.

\section{The linear divisor weight}

On the ordered simplex \(\Delta_r=\{b_1>\cdots>b_r>0,\ \sum_i b_i=1\}\) put
\[
 \dd\mu_r=\frac{\dd b_2\cdots\dd b_r}{\prod_i b_i},
 \qquad D_rH(\mathbf b)=\sum_{I\subseteq\{1,\ldots,r\}}(-1)^{|I|}H(b(I)).
\]
Take \(\mu_1\) to have unit mass at \(b_1=1\). Following the logarithmic centering in Drappeau and Maynard~\cite[\S2 and (4.5)]{DM}, set
\begin{equation}\label{eq:profile}
 H=\frac{43H_2+17H_3}{60},\qquad H_j(t)=(1/2-t)_+^j .
\end{equation}
If \(r\equiv j\bmod 2\), pairing complementary subsets shows that \(2D_rH_j\) is the \(r\)-th difference of the polynomial \((1/2-t)^j\). Thus \(D_rH_j=0\) when also \(r>j\). For \(b_1>1/2\) the subsets containing index \(1\) contribute zero, and the other terms form a difference of order \(r-1\) of the same polynomial. In that region \(D_rH_j=0\) for \(r\ge j+2\).

For \(r\le3\) the differences are nonnegative. In rank one \(D_1H_j=H_j(0)\). In ranks two and three the differences are
\[
\begin{array}{c@{\qquad}cc}
 & H_2 & H_3\\ \midrule
 r=2 & b_1b_2 & 1/8-(1/2-b_2)^3\\[2pt]
 r=3 & \begin{cases}2b_2b_3,&b_1\ge1/2,\\
                   1/2-\sum_i b_i^2,&b_1\le1/2\end{cases}
     & 3b_1b_2b_3 .
\end{array}
\]
Define the lower contributions
\[
 E_j=c_2\int_{\mathcal D_2}D_2H_j\dd\mu_2,\qquad
 O_j=c_3\int_{\mathcal D_3}D_3H_j\dd\mu_3+
           (c_2\rho-c_3)\int_{\mathcal S}D_3H_j\dd\mu_3 .
\]
On \(\mathcal D_2\) we have \(0<x=1/2-b_2<1/14\). The quotient of the cubic weight by \(b_1b_2\) is \(x+1/(4(1/2+x))\), so
\begin{equation}\label{eq:even}
 E_2=\frac{c_2}{14},\qquad
 E_3=c_2\left(\frac{1}{392}+\frac14\log(8/7)\right).
\end{equation}

For the quadratic triple weight, the part of \(\mathcal D_3\) with \(b_1>1/2\) contributes \(2\log(4/3)-1/2\) to the integral. Indeed, with \(z=b_3\), the inner integral of \(2/(1-z-b_2)\) over \((1-z)/3<b_2<1/2-z\) is \(2\log(4(1-z)/3)\), which is integrated over \(0<z<1/4\). Every triple with \(b_1<1/2\) belongs to \(\mathcal D_3\), since \(b_2\ge(1-b_1)/2\). There set \(x_i=1-2b_i\), with elementary symmetric functions \(e_2,e_3\). The quotient \(D_3H_2/\prod b_i\) is \(4e_2/(e_2-e_3)\ge4\). By symmetry and the Jacobian \(1/4\), this region contributes at least
\[
 \frac16\int_{\substack{x_i>0\\\sum_i x_i=1}}(1+3e_3)\dd x_2\dd x_3
 =\frac7{80},
\]
using \(e_2\le1/3\). The \((b_2,b_3)\)-areas of \(\mathcal D_3\) and \(\mathcal S\) are \(1/24\) and \(1/120\). Integrate from \(\max(b_3,(1-b_3)/3)\) or \(\max(b_3,1-3b_3)\) to \((1-b_3)/2\), respectively, wherever the interval is nonempty. The region \(\mathcal S\) lies in \(b_1<1/2\). Consequently
\begin{equation}\label{eq:odd}
 \begin{split}
 O_2&\ge c_3\big(2\log(4/3)-33/80\big)+(c_2\rho-c_3)/30,\\
 O_3&=c_3/8+(c_2\rho-c_3)/40 .
 \end{split}
\end{equation}

Write \(V_{r,j}=\int_{\Delta_r}|D_rH_j|\dd\mu_r\). Above three factors the quadratic weight contributes only on odd \(r\) in \(b_1\le1/2\). The cubic weight contributes only on even \(r\), and only for \(r=4\) can it contribute in \(b_1>1/2\). There \(D_4H_3=6b_2b_3b_4\), and its integral is
\(\frac12\int_{1/2}^1(1-x)^2\dd x/x=(\log 2-5/8)/2\).
Since \(2\rho^3<1.224\), the upper bounds in \eqref{eq:upper} give the following costs for \(r\ge4\). The inequalities are proved in Appendix~\ref{sec:bounds}.
\begin{align}
 T_2&=\sum_{\substack{r\ge5\\r\text{ odd}}}V_{r,2}<0.0642, \label{eq:t2}\\
 T_3&=\sum_{\substack{r\ge4\\r\text{ even}}}V_{r,3}
             +0.224\,(\log 2-5/8)/2<0.0958. \label{eq:t3}
\end{align}
For parity multipliers \(1+w\) and \(1-w\), the lower contribution from \(r\le3\) minus the upper contribution from \(r\ge4\) is at least
\begin{equation}\label{eq:gap}
 (1+w)\frac{43E_2+17(E_3-T_3)}{60}
 +(1-w)\frac{43(O_2-T_2)+17O_3}{60}
 > 0.00022\qquad(-1\le w\le1).
\end{equation}
Indeed the two coefficients exceed \(0.00011\) and \(0.00013\), respectively, by \eqref{eq:even}--\eqref{eq:t3}. For the rational comparisons use \(\rho>28/33\) and three terms each of \(2\operatorname{arctanh}(1/7)\) and \(2\operatorname{arctanh}(1/15)\). The disjoint parities above three factors allow the absolute values in \eqref{eq:t2} and \eqref{eq:t3} to be used directly for \(H\).

\section{Intervals and progressions}

Let \(J=(X,X+Y]\), \(L=\log X\), and \(M_0=Y/(\varphi(m)L)\). Set \(C=AB\). We will choose \(\alpha<\epsilon\), so \(P^-(n)>X^\epsilon\) ensures \((n,AB)=1\). On those integers, substituting \(y=Ax\bmod n\) gives \(K_{A,B}(n)=K_C(n)\).

\subsection{Smoothing and signed cancellation}

Fix a smooth cutoff \(\psi\) with values in \([0,1]\), zero for \(v\le2\) and one for \(v\ge3\). For \(0<h<1/8\), set
\(H_{j,h}(t)=H_j(t)\psi((1/2-t)/h)\) on \(t\ge0\) and \(H_h=(43H_{2,h}+17H_{3,h})/60\). Use a common compactly supported extension on the left for each pair \(H_j,H_{j,h}\).

Define
\[
 f(u)=\frac{2|\sin(u/2)|}{u}\quad(u>0),\qquad
 F(s)=\int_0^\infty e^{-su}f(u)\dd u\quad(s>0).
\]
Then \(F(s)\le1/s\). Integrating over successive periods of \(2|\sin(u/2)|\) gives
\begin{equation}\label{eq:fprime}
 -F'(s)=\frac{\coth(\pi s)}{s^2+1/4},\qquad -sF'(s)\le4/\pi.
\end{equation}
The inequality follows from \(x\coth x\le 1+x^2/3\), by comparing coefficients in \(x\cosh x\le(1+x^2/3)\sinh x\), and \(\pi^2<12\).

\begin{lemma}\label{lem:smooth}
For \(j=2,3\),
\[
 \sum_{r\ge1}\int_{\Delta_r}|D_r(H_j-H_{j,h})|\dd\mu_r\ll h^{j-4/\pi}.
\]
\end{lemma}

\begin{proof}
The defect is a translate and rescaling of \(h^j v_+^j(1-\psi(v))\), so its Fourier transform is \(O(h^{j+1}(1+h|t|)^{-j-1})\). The absolute finite-difference factor at frequency \(t>0\) is \(\prod_i2|\sin(tb_i/2)|\). On the full simplex its integral against \(\prod_i b_i^{-1}\dd b_2\cdots\dd b_r\) is \(t f^{*r}(t)\), by \(u_i=tb_i\), with convolution on \(\mathbb R_+\). The ordered integral is \(1/r!\) times this. Thus Fourier inversion bounds the sum by
\[
 \ll h^{j+1}\int_0^\infty\frac{tG(t)}{(1+ht)^{j+1}}\dd t,\qquad
 G(t)=\sum_{r\ge1} f^{*r}(t)/r! .
\]
By \eqref{eq:fprime}, \(F(1/T)\le(4/\pi)\log T+O(1)\) for \(T\ge1\). The Laplace transform of \(G\) is \(e^{F(s)}-1\), so \(\int_0^T G(t)\dd t\le e(e^{F(1/T)}-1)\ll T^{4/\pi}\). The range \(t\le1/h\) and the dyadic ranges above it give the stated bound, as \(j>4/\pi\).
\end{proof}

Set \(W_h(n)=\sum_{d\mid n}\mu(d)H_h(\log d/\log n)\) for \(n\in(X,2X]\). Nonzero terms have \(d\le(2X)^{1/2-2h}\le X^{1/2-h}\) for large \(X\).

\begin{lemma}\label{lem:signed}
For fixed \(0<h<1/8\), \(m\le X^{h/8}\), \((a,m)=1\), and \(1\le|C|\le X^{h/100}\),
\[
 \sum_{d\le X^{1/2-h}}\ \sup_{X\le U\le V\le2X}
 \left|\sum_{\substack{U<n\le V\\d\mid n,\ n\equiv a\bmod m}}
           \mu^2(n)K_C(n)\right|\ll_h X^{1-h/6}.
\]
\end{lemma}

\begin{proof}
Expand \(\mu^2(n)=\sum_{v^2\mid n}\mu(v)\). For \(v\le X^{h/5}\) put \(q=[d,v^2]\). A nonempty congruence condition requires \((q,m)=1\) and has the form \(n\equiv qc\bmod qm\), with \(c\equiv a\bar q\bmod m\). Steiner's estimate~\cite[Theorem~18]{Steiner} for prefix sums of \(S(1,C;n)/n\) is bounded, up to \(X^{o(1)}\), by
\[
 |C|\left(X^{1/6}q^{-1/3}+m^{1/2}
                       \big(1+X/(qm)^2\big)^{2\vartheta}\right),
 \qquad 0\le\vartheta\le7/64 .
\]
In that theorem the two spectral coefficient factors are \(O(|C|^{7/12})\) and \(O(|C|^{1/2})\), and the exceptional-spectrum factor is \(O(|C|^{3\vartheta/2}(1+X/(qm)^2)^{2\vartheta})\). The first coefficient \(1\) makes the common divisor of the two coefficients equal to one. Partial summation to \(K_C(n)\) costs \(\sqrt X\). Since \(q\ge d\), summation over \(d\le D=X^{1/2-h}\), for each \(v\), gives at most
\[
 |C|X^{1/2+o(1)}
       \left(X^{1/6}D^{2/3}+m^{1/2}D+
                      m^{1/2}X^{2\vartheta}D^{1-4\vartheta}\right).
\]
Before the factors \(|C|\) and \(X^{h/5}\) from summing over \(v\), the saving is at least \(h/2\), since \(1-4\vartheta\ge9/16\) and \(m^{1/2}\le X^{h/16}\). For \(v>X^{h/5}\) the Weil and divisor bounds give at most \(X^{o(1)}\sum_{X^{h/5}<v\le\sqrt{2X}}(2X/v^2+1)\ll X^{1-h/5+o(1)}\). Both contributions satisfy the lemma.
\end{proof}

Each coefficient \(H_h(\log d/\log t)\) on \([X,2X]\) has bounded supremum and total variation, by monotonicity of \(\log d/\log t\) and smoothness of \(H_h\). For \(\delta<h/8\), \(\delta+\sigma<h/6\), and \(\alpha<h/100\), Lemma~\ref{lem:signed} thus gives \(o(M_0)\) for \(\sum_{n\in J,\ n\equiv a\bmod m}\mu^2(n)W_h(n)K_C(n)\).

The absolute contribution from \(p\mid n\) with \(p\le X^\epsilon\) is \(O_h(\epsilon M_0)\). To prove this, Fourier inversion in \(W_h\) multiplies the factors \(1-e^{it\log p/\log n}\) over \(p\mid n\) on squarefree integers. With \(u=1+|t|\), their product times \(|K_C(n)|\) is bounded by the multiplicative function \(f_u\) given by
\[
 f_u(p)=4\min(1,u\log p/L),\qquad f_u(p^k)=0\quad(k\ge2).
\]
Extract \(p\le X^\epsilon\), \(p\nmid m\), and apply Shiu's theorem~\cite[Theorem~20.3]{Kouk} to the remaining factor in the class \(a\bar p\bmod m\) and interval of length \(Y/p\). Here \(0\le f_u\le\tau_4\), the endpoint is \((X+Y)/p\), and \(Y/(pm)\ge((X+Y)/p)^{1/2}\) for large \(X\) when \(\epsilon,\delta,\sigma<1/10\). The bound is
\[
 \ll \frac{M_0}{p}\exp\!\left(\sum_{\ell\le2X,\ \ell\ {\rm prime}}
                                      \frac{f_u(\ell)}{\ell}\right)
 \ll \frac{M_0}{p}u^4 .
\]
The first inequality uses Mertens' estimate on the excluded local factors in Shiu's exponential. For the second, split the prime sum at \(X^{1/u}\). The part below the split is \(O(1)\) by \(\sum_{\ell\le z}(\log\ell)/\ell\ll\log z\), and the part above is at most \(4\log u+O(1)\) by Mertens' theorem. If \(X^{1/u}<2\), then \(u\gg L\) gives the same bound. Now \(\sum_{p\le X^\epsilon}f_u(p)/p\ll u\epsilon\), and integration against \(|\widehat H_h(t)|\) gives the assertion. In particular, on the set \(\mathcal N\) of squarefree \(n\in J\) in the class \(a\bmod m\) with \(P^-(n)>X^\epsilon\), we have
\begin{equation}\label{eq:roughsigned}
 \left|\sum_{n\in\mathcal N}W_h(n)K_C(n)\right|
          \le \bigl(O_h(\epsilon)+o(1)\bigr)M_0.
\end{equation}

\subsection{Prime counts in boxes}

For fixed \(\epsilon\) there are at most \(R=\lceil 2/\epsilon\rceil\) prime factors in \(\mathcal N\). Partition the prime variables into bins \((P,P(1+\Delta)]\) with \(\Delta=X^{-\xi}\), and take \(\sigma<\xi\). For each \(m\), denote its possible exceptional real character and zero by \(\chi_*\) and \(\beta\), in the sense of Thorner and Zaman~\cite[Theorem~1.1]{TZ}. In a reduced class \(u\bmod m\), for any fixed tolerance \(\zeta>0\) the count in a bin is
\begin{equation}\label{eq:pnt}
 \frac{B_P}{\varphi(m)}(1-\chi_*(u)t_P)(1+O(\zeta)),\qquad
 B_P=\int_P^{P(1+\Delta)}\frac{\dd v}{\log v},\qquad
 t_P=\frac1{P\Delta}\int_P^{P(1+\Delta)}v^{\beta-1}\dd v.
\end{equation}
The exceptional term is absent when there is no such zero. To apply the estimate at \(P\gg X^\epsilon\), use \(1-\chi_*(u)t_P\gg m^{-1/2}\) by \cite[(1.2)]{TZ}. The weighted length divided by \(\varphi(m)\) exceeds \((P(1+\Delta))^{32/37+\eta_0}\) if \(\xi+3\delta/2<\epsilon(1-32/37-\eta_0)\), for fixed sufficiently small \(\eta_0>0\). The denominator in the exponential error is \(\log m+O(L^{2/3}(\log L)^{1/3})\), giving tolerance \(\zeta\) after decreasing \(\delta\). Division by \(\log P\) removes the prime logarithms with a relative error \(o(1)\). For \(m=1\) count the unit class modulo \(2\).

A box with product comparable to \(X\) has \(\gg X^{1-r(\xi+3\delta/2)}L^{-r}\) tuples for every prescribed pattern of unit classes. Taking \(R(\xi+3\delta/2)<\eta/2\) makes this sufficient for the uniform trace estimates of Section~\ref{sec:boxes} on each compact region there. Summing the modeled counts over unit patterns \(u_1\cdots u_r=a\bmod m\) gives the density factor
\[
 \frac1{\varphi(m)^{r-1}}\sum_{u_1\cdots u_r=a}
       \prod_i(1-\chi_*(u_i)t_{P_i})
     =1+(-1)^r\chi_*(a)\prod_i t_{P_i}.
\]
Every nonempty proper subset in the expansion has character average zero, by varying a slot in the subset against one outside it. The full subset contributes \(\chi_*(a)\). The errors in \eqref{eq:pnt} cost \(O_R(\zeta)\) in this factor, since each slot multiplier is at most two. Moreover \(\prod_i t_{P_i}=X^{\beta-1}+O_R(1/L)\), by averaging \((\prod_i v_i)^{\beta-1}\) and using \(\sup_{0\le t\le1}tX^{-t}\ll1/L\) with \(\prod_i v_i\asymp X\). Write \(w=\chi_*(a)X^{\beta-1}\), with \(w=0\) when the exceptional term is absent.

For decreasing prime factors put \(\mathbf b(n)=(\log p_i/\log n)_{i=1}^r\). The change of variables \(z=\prod_i v_i\), \(b_i=\log v_i/\log z\), gives
\begin{equation}\label{eq:jacobian}
 \prod_i\frac{\dd v_i}{\log v_i}=\frac{\dd z}{\log z}\dd\mu_r .
\end{equation}
Each squarefree integer has one decreasing tuple. Summing \(\prod_i B_{P_i}\) corresponds to integrating \eqref{eq:jacobian}, giving total mass \(O_\epsilon(Y/L)\) for the boxes meeting \(J\). The boxes crossing an endpoint lie in product strips of width \(O_R(X\Delta)\), so their class count is \(O_{R,\epsilon}(X\Delta/(\varphi(m)L))=o(M_0)\). The cutoff is \(b_r>\epsilon+O_\epsilon(1/L)\). At fixed \(\epsilon\), strips about the comparison hyperplanes have arbitrarily small \(\mu_r\)-measure. In such strips count by \eqref{eq:pnt}, allowing all tuples in coincident bins, and use \(|K_C|\le2^R\).

Off these strips, freeze the weights within each bin and sum \eqref{eq:pnt}. A fixed bounded, piecewise continuous weight in \(\mathbf b(n)\) then contributes its integral over \(\Delta_r\cap\{b_r>\epsilon\}\) times \(M_0(1+(-1)^r w)\), up to an arbitrarily small fixed error times \(M_0\) and \(o(M_0)\). For a nonnegative weight multiplied by \(|K_C|\), insert the corresponding bounds of Section~\ref{sec:boxes}. In particular the ordinary count satisfies \(|\mathcal N|\ll_\epsilon M_0\).

\subsection{Counting each sign}

On \(\mathcal N\) let \(W(n)=D_rH(\mathbf b(n))\), where \(r=\omega(n)\). The smoothed weight \(W_h(n)\) is the same finite difference with \(H_h\). Since the box means of \(|K_C|\) are at most \(2+o(1)\), including the Weil bound at \(r=1\), and \(1+(-1)^r w\le2\), the comparison applied to \(|D_r(H-H_h)|\) costs at most
\[
 4M_0\sum_{r\ge1}\int_{\Delta_r}|D_r(H-H_h)|\dd\mu_r
\]
up to the fixed tolerance and \(o(M_0)\). Lemma~\ref{lem:smooth} bounds this by \(O(h^{2-4/\pi}M_0)\).

Choose \(h\) first to make the smoothing error small compared to \eqref{eq:gap}. Then choose \(\epsilon\) to make \(O_h(\epsilon)\) in \eqref{eq:roughsigned} and the loss from \(b_r\le\epsilon\) in the lower integrals small. The latter follows from \eqref{eq:even} and the bounded triple quotients \(D_3H_j/\prod b_i\), since \(0\le D_3H_2\le2b_2b_3\) and \(b_1\ge1/3\). Fix the compact regions and the tolerance next. Finally choose the exponents \(\xi,\delta,\sigma,\alpha>0\) satisfying the previous strict inequalities and \(\alpha<\epsilon\).

Write \(A_{\le3}\) and \(A_{\ge4}\) for the sums of \(|W K_C|\) on \(\mathcal N\) with the indicated numbers of prime factors, and \(S\) for the full sum of \(W K_C\) on \(\mathcal N\). By \eqref{eq:gap}, \eqref{eq:roughsigned}, and the bounds for smoothing and transfer,
\[
 A_{\le3}-A_{\ge4}-|S|\gg M_0 .
\]
Let \(S_{\le3}\) be the signed sum over at most three prime factors. On these integers \(W\ge0\), and the weighted absolute mass of sign \(s\) is
\[
 \tfrac12(A_{\le3}+sS_{\le3})
 \ \ge\ \tfrac12(A_{\le3}-A_{\ge4}-|S|)
 \ \gg\ M_0 .
\]
Here \(|S_{\le3}|\le A_{\ge4}+|S|\). The bound \(|\mathcal N|\ll_\epsilon M_0\), together with boundedness of \(W\) on the first three ranks, permits discarding \(|K_C|\le\kappa\) for a sufficiently small fixed \(\kappa>0\). Each remaining summand on these ranks is bounded by a constant, by \(|K_C|\le8\). This proves Theorem~\ref{thm:main}.

\appendix
\section{Bounds for the simplex integrals}\label{sec:bounds}

If \(r\ge j+1\) has the parity of \(j+1\), Fourier inversion gives \(D_rH_j\), up to a sign, as
\begin{equation}\label{eq:fourier}
 \frac{j!}{\pi}\int_0^\infty t^{-j-1}\prod_i2\sin(tb_i/2)\dd t .
\end{equation}
Indeed the \((j+1)\)-st distributional derivative of \(H_j\) is a signed atom of magnitude \(j!\) at \(1/2\). The differences cancel the centering phase and annihilate polynomials of degree at most \(j\). Taking absolute values and integrating on the simplex gives \(t f^{*r}(t)/r!\) for the absolute sine product, as in Lemma~\ref{lem:smooth}. The Laplace integral for \(t^{-j}\) and Tonelli's theorem yield
\begin{equation}\label{eq:laplace}
 V_{r,j}\le\frac{j}{\pi r!}\int_0^\infty s^{j-1}F(s)^r\dd s.
\end{equation}
Convergence follows from \(F(s)\le1/s\) and \eqref{eq:fprime}.

\subsection{Three exact integrals}

Inclusion and exclusion gives \(D_rH_j/(j!\prod b_i)\) as the \((r-1-j)\)-th derivative at zero of the density of the sum of independent uniforms on \([-b_i/2,b_i/2]\). The density is even and nonincreasing on the positive half-line because convolution with a centered uniform preserves this property. Its value and second derivative give \(D_4H_3\ge0\), \(D_5H_2\le0\), and \(D_6H_3\le0\). Integrate the signed kernel in \eqref{eq:fourier} at these pairs to obtain equality in \eqref{eq:laplace} with \(F(s)\) replaced by \(2\arctan(1/(2s))\).

Let \(B_k=\int_0^{\pi/2}u^k\cot u\dd u\). Substituting \(s=\tfrac12\cot u\) and integrating by parts gives
\[
 V_{4,3}=\frac{3B_1-B_3-\pi^3/16}{3\pi},\qquad
 V_{5,2}=\frac{80B_3-\pi^5/8}{60\pi},\qquad
 V_{6,3}=\frac{10B_3-B_5-\pi^5/64}{15\pi}.
\]
For \(k=1,3,5\), integrate \(u^k\cot u\) by parts and use the Abel limit of the Fourier series for \(\log(2\sin u)\) to obtain
\[
 B_1=\frac{\pi\log2}{2},\qquad
 B_3=\frac{\pi^3\log2}{8}-\frac{9\pi}{16}\zeta(3),\qquad
 B_5=\frac{\pi^5\log2}{32}-\frac{15\pi^3}{32}\zeta(3)
                              +\frac{225\pi}{64}\zeta(5).
\]
These give \(V_{4,3}<0.081300\), \(V_{5,2}<0.035710\), and \(V_{6,3}<0.004908\), using \(3.14159<\pi<3.14160\) from Machin's formula, eight terms of the \(\operatorname{arctanh}\) series for \(\log 2\), and the first \(100\) terms of the zeta series with their integral-test remainders. Also \((\log2-5/8)/2<0.034074\).

\subsection{Quadratic second moments}

For odd \(r\ge7\) put \(s=4/r\) and
\[
 I_r=\int_0^1\frac{((1+u)^s-(1-u)^s)^r}{u^3}\dd u,\qquad
 p_r=\frac{r}{\mathrm B(4-s,s)}\int_0^{1/2}v^{3-s}(1-v)^{s-1}\dd v.
\]
Apply Cauchy--Schwarz to \(r!V_{r,2}\) on the full simplex with squared factors \(\prod_i b_i^{s-1}\) and \(|D_rH_2|^2\prod_i b_i^{-1-s}\). The first may be integrated over \(\max b_i\le1/2\), since \(D_rH_2\) vanishes elsewhere. Its integral is \((1-p_r)\Gamma(s)^r/6\), since the excluded events \(b_i>1/2\) are disjoint and \(1-b_i\) has beta law \(\mathrm B(4-s,s)\) under the Dirichlet probability density.

For the second integral, put \(x_i=b_i/b_r\) for \(i<r\), \(x_r=1\), and \(T=\sum_i x_i\). The Jacobian is \(T^{-r}\) and the centered quadratic difference has degree two, so the total radial factor is \(T^{rs-4}=1\). In the square of \eqref{eq:fourier} write the two frequencies as \(t,ut\) with \(0<u<1\), and double the integral. The substitution \(y_i=tx_i\) gives \(r-1\) copies of the integral below and leaves \(t^{-5+(r-1)s}\dd t=t^{-1-s}\dd t\), giving the last copy. The integral in question is
\[
 \int_0^\infty4\sin(y/2)\sin(uy/2)y^{-1-s}\dd y
 =2^{1-s}(-\Gamma(-s))\cos(\pi s/2)\big((1+u)^s-(1-u)^s\big).
\]
The integral with absolute values is \(O_s(u^s)\) by \(2|\sin(uy/2)|\le\min(2,uy)\), so Fubini applies since \(rs=4\). The second squared factor integrates to \(8/\pi^2\) times the integral of the \(r\)-th power of this kernel against \(\dd u/u^3\). Euler's reflection formula gives
\begin{equation}\label{eq:critical}
 V_{r,2}^2\le(1-p_r)\frac{\pi^{r-2}I_r}{12(r!)^2s^r\sin^r(\pi s/2)}.
\end{equation}

The substitution \(x=((1-u)/(1+u))^{1/r}\) gives the positive series
\[
 I_r=32r\int_0^1\frac{x^{r-1}(1-x^4)^r}{(1-x^{2r})^3}\dd x
    =8r\,r!\sum_{k\ge0}\frac{\binom{k+2}{2}}{\prod_{i=0}^{r}(r(2k+1)/4+i)}.
\]
The sum over \(k\ge40\) before multiplication by \(8r\,r!\) is at most \(2(2/r)^{r+1}39^{2-r}/(r-2)\) by \(\binom{k+2}{2}\le2k^2\) and the integral test. For \(p_r\), expand \((1-v)^{s-1}\) in the beta integral to get
\[
 p_r\ge\frac{6r\sin(\pi s)\,2^{s-4}}{\pi(1-s)(2-s)(3-s)}
    \sum_{k=0}^{13}\frac{(1-s)_k}{2^k k!(4-s+k)},
\]
where \((1-s)_k\) denotes the rising factorial. Inserting these bounds in \eqref{eq:critical} gives the following upper bounds. Use six terms of the alternating sine series, with the lower endpoint for \(\pi\) in positive terms and the upper endpoint in negative terms. For \(2^s\), use eight terms of the exponential series at \(s\) times the six-term lower bound for \(\log2\).
\[
\begin{array}{c@{\qquad}rrrrrr}
 \toprule
 r & 7 & 9 & 11 & 13 & 15 & 17\\
 10^6 V_{r,2}\text{ upper bound} & 16030 & 6800 & 3026 & 1382 & 641 & 301\\
 \bottomrule
\end{array}
\]

\subsection{The two tails}

Let \(R_m(v)=\sum_{r\ge m,\ r\equiv m\bmod2}v^r/r!\). By \eqref{eq:laplace}, the two tails are bounded by
\[
 \frac{j}{\pi}\int_0^\infty s^{j-1}R_m(F(s))\dd s,\qquad
 (j,m)\in\{(2,19),(3,8)\}.
\]
Put \(b=1/16\), \(\pi_-=3.14159\) and \(P_8(v)=\sum_{k=1}^8v^k/k!\). Split each dyadic interval in \([b,16]\) into eight equal cells. At their endpoints bound \(-F'(x)\) by
\[
 A(x)=\frac{1+2/P_8(2\pi_-x)}{x^2+1/4}.
\]
Since \(-F'\) is the Laplace transform of the nonnegative function \(2|\sin(u/2)|\), it is convex. Starting with \(U(16)=1/16\), set
\[
 U(x)=U(y)+\left\lceil (y-x)(A(x)+A(y))/2\right\rceil_{9}
\]
on successive cells \([x,y]\) from right to left. The ceiling is to a multiple of \(10^{-9}\). The trapezoid bound gives \(F(x)\le U(x)\), and the recurrence gives \(U(b)<9/2\). On \([0,9/2]\),
\[
 R_m(v)\le Q_m(v)
 :=\sum_{\substack{m\le r\le36\\r\equiv m\bmod2}}\frac{v^r}{r!}
   +\frac{(9/2)^{37}}{37!\,(1-(9/2)/38)} .
\]
Both \(F\) and \(R_m\) are convex, and \(R_m\) is increasing. Thus the piecewise linear interpolant \(L_m\) of the endpoint values \(Q_m(U(x))\) majorizes \(R_m(F(s))\) on \([b,16]\).

For \(0<s<b\), use \(F(s)\le U(b)+(4/\pi_-)\log(b/s)\). With \(u=U(b)\) and \(q=4/(j\pi_-)\), termwise integration after \(s=be^{-t}\) gives the upper bound
\[
 \int_0^b s^{j-1}R_m(F(s))\dd s
 \le \frac{b^j}{j(1-q^2)}
 \left(\sum_{k=0}^m\frac{u^k q^{m-k}}{k!}
                  +\frac{u^{m+1}}{(m+1)!\,(1-u/(m+2))}\right)
 =:B_{j,m}.
\]
In fact the integrated \(r\)-th term is \((b^j/j)\sum_{k=0}^r u^k q^{r-k}/k!\). Summing first over \(r\) of the chosen parity gives the formula, with the exponential tail for \(k>m\) bounded geometrically. On \(s\ge16\), \(F(s)\le1/s\) gives \(R_m(F(s))\le 2s^{-m}/m!\).

The resulting rational comparisons are
\[
 \frac{j}{\pi_-}\left(
      B_{j,m}+\int_b^{16}s^{j-1}L_m(s)\dd s+
                 \frac{2\cdot16^{j-m}}{m!(m-j)}\right)
 <
 \begin{cases}
 0.00027,&(j,m)=(2,19),\\
 0.00192,&(j,m)=(3,8).
 \end{cases}
\]
The middle integral is a sum over the \(64\) cells. With the finite contributions this gives \eqref{eq:t2} and \eqref{eq:t3}.

\par\medskip\noindent\textbf{Acknowledgment.}\enspace
The author used OpenAI's GPT-6.2 Astra to formulate the results, develop and review the proofs, and draft the manuscript.


\begin{thebibliography}{99}
\bibitem{DM} S. Drappeau and J. Maynard, \href{https://doi.org/10.1090/proc/14239}{Sign changes of Kloosterman sums and exceptional characters}, \emph{Proc. Amer. Math. Soc.} 147 (2019), 61--75.
\bibitem{FKM} \'E. Fouvry, E. Kowalski and P. Michel, \href{https://doi.org/10.1215/00127094-2690587}{Algebraic trace functions over the primes}, \emph{Duke Math. J.} 163 (2014), 1683--1736.
\bibitem{FM} \'E. Fouvry and P. Michel, \href{https://doi.org/10.4007/annals.2007.165.675}{Sur le changement de signe des sommes de Kloosterman}, \emph{Ann. of Math.} (2) 165 (2007), 675--715.
\bibitem{Katz} N. M. Katz, \emph{Gauss Sums, Kloosterman Sums, and Monodromy Groups}, Ann. of Math. Stud. 116, Princeton University Press, 1988.
\bibitem{Kouk} D. Koukoulopoulos, \href{https://doi.org/10.1090/gsm/203}{The Distribution of Prime Numbers}, Grad. Stud. Math. 203, American Mathematical Society, 2019.
\bibitem{Matomaki} K. Matom\"aki, \href{https://doi.org/10.24033/bsmf.2609}{A note on signs of Kloosterman sums}, \emph{Bull. Soc. Math. France} 139 (2011), 287--295.
\bibitem{Steiner} R. S. Steiner, \href{https://doi.org/10.1112/mtk.12232}{Kloosterman sums do not correlate with periodic functions}, \emph{Mathematika} 70 (2024), e12232. \href{https://arxiv.org/abs/2302.06409}{arXiv:2302.06409}.
\bibitem{TZ} J. Thorner and A. Zaman, \href{https://doi.org/10.1007/s00209-023-03414-3}{Refinements to the prime number theorem for arithmetic progressions}, \emph{Math. Z.} 306 (2024), Paper No. 54.
\bibitem{XL} Y. Xiao and H. Li, \emph{Selberg sieve weights and sign changes of Kloosterman sums. II. Square-free moduli with at most four prime factors}, \href{https://arxiv.org/abs/2609.24255v2}{arXiv:2609.24255v2}, 2026.
\bibitem{Xi15} P. Xi, \href{https://doi.org/10.1007/s00605-014-0653-z}{Sign changes of Kloosterman sums with almost prime moduli}, \emph{Monatsh. Math.} 177 (2015), 141--163.
\bibitem{Xi20} P. Xi, \href{https://doi.org/10.1007/s00222-019-00924-y}{When Kloosterman sums meet Hecke eigenvalues}, \emph{Invent. Math.} 220 (2020), 61--127.
\end{thebibliography}
\end{document}